\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Inner product against comparison trees: the correlation is at most the chance that floor(N/2) fair coins show at most k heads},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\IP}{\mathrm{IP}}
\newcommand{\corr}{\operatorname{corr}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Z}{\mathbb{Z}}

\title{Inner product against comparison trees: the correlation is at most the chance that $\lfloor N/2\rfloor$ fair coins show at most $k$ heads}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\mathrm{IP}_N(x,y)=\sum_ix_iy_i\bmod2$ on $\{0,1\}^N\times\{0,1\}^N$, and consider decision trees whose queries are comparisons $[a(x)\ge b(y)]$, with arbitrary real $a,b$, and which make at most $k$ queries on every path; they include every Boolean function of $k$ halfspaces, every threshold circuit of any depth in which $k$ gates read the input, and every linear decision tree of depth $k$. We prove that such a tree has correlation at most $\Pr[\mathrm{Bin}(\lfloor N/2\rfloor,\frac12)\le k]$ with $\mathrm{IP}_N$ under the uniform distribution, the chance that $\lfloor N/2\rfloor$ fair coins show at most $k$ heads, by halving both sides at once; the proof applies to every finite matrix with entries in $[-1,1]$, with a bound in terms of its normalized operator norm. Lemmas of Chattopadhyay, Lovett and Vinyals (2019) on greater-than-oracle protocols, combined with Lindsey's lemma, already imply, though that paper does not state it, the correlation bound $2^{-(N/2)(1-H(2k/N))}$ for $0<k<N/4$, where $H$ is the binary entropy, hence $2^{-\Omega(N)}$ for every $k\le\varepsilon N$ with a fixed $\varepsilon<1/4$, and that greater-than-oracle protocols that send no other bits need $N/4-O(\sqrt N)$ oracle calls on some input for constant advantage on uniform inputs; for even $N$ our bound is at least as strong at every $k$. The bound from their lemmas gives nothing for $k\ge N/4$, while a sharper form of our bound, equal to it for even $N$, is below $1$ for every $k<\lceil N/2\rceil$, so such a tree errs on a positive fraction of inputs. The same bookkeeping shows that trees with correlation $\xi$ make at least $(\frac14-o(1))\xi N$ queries on average as $N\to\infty$, for every fixed $\xi>0$; Gr\"oger and Tur\'an's average-depth bound has the constant $1/(4\log_23)$ in place of $\frac14$.
\end{abstract}

\section{Introduction}

For $x,y\in\{0,1\}^N$ let $\IP_N(x,y)=\sum_{i=1}^Nx_iy_i\bmod2$, and for $h:\{0,1\}^N\times\{0,1\}^N\to\{0,1\}$ let
\[
\corr(h)=\bigl|\mathbb E_{x,y}(-1)^{h(x,y)+\IP_N(x,y)}\bigr|,
\]
with $x,y$ independent and uniform; $h$ agrees with $\IP_N$ or with its negation on a $\frac12+\frac12\corr(h)$ fraction of the inputs. Inner product is the standard example of a function with small discrepancy, and how many threshold gates (halfspaces) a function needs before it can correlate with $\IP_N$ is a long-standing question about threshold circuits; the correlation bounds of this kind stated before cover about $N/\log N$ gates, or $k\le0.146N$ halfspaces, while lemmas of Chattopadhyay, Lovett and Vinyals imply, without stating it, correlation $2^{-\Omega(N)}$ for every $k\le\varepsilon N$ with a fixed $\varepsilon<1/4$ (see ``Earlier bounds'' below). Write $[P]$ for $1$ if $P$ holds and $0$ otherwise, $\Bin(t,\frac12)$ for the number of heads in $t$ fair coin tosses, $\log$ for $\log_2$, $H(p)=-p\log p-(1-p)\log(1-p)$ for the binary entropy (with $0\log0=0$), and $m=\lfloor N/2\rfloor$ throughout. Our main result, Theorem~\ref{thm:ip}, bounds the correlation of every comparison tree (defined next) with at most $k$ queries on every path by $\Pr[\Bin(m,\frac12)\le k]$, for every $N$ and every $k$.

\paragraph{The model.} A \emph{comparison query} on $X\times Y$ is $[a(x)\ge b(y)]$ with $a:X\to\R$ and $b:Y\to\R$ arbitrary. A \emph{comparison tree} is a finite rooted binary tree whose inner nodes carry comparison queries (each node its own $a,b$, so a query may depend on all earlier answers) and whose leaves carry labels in $\{0,1\}$; $h(x,y)$ is the label of the leaf that $(x,y)$ reaches. In Section~\ref{sec:general} the tree may also ask \emph{one-sided bits}: a bit $u(x)$ that depends on $x$ alone, or $v(y)$ on $y$ alone. A halfspace $[\sum_i\alpha_ix_i+\sum_i\beta_iy_i\ge\theta]$ with real coefficients is the comparison query with $a=\sum_i\alpha_ix_i-\theta$ and $b=-\sum_i\beta_iy_i$. So comparison trees with at most $k$ queries on every path contain:
\begin{enumerate}[(i),nosep]
\item every Boolean function of $k$ halfspaces, also when the $j$-th halfspace is chosen according to the values of the earlier ones (for $k=2$: evaluate one halfspace, then pick the second by its answer);
\item every threshold circuit of any depth, with real weights and any readout of its gate values, of which at most $k$ gates read the input (the other gates only combine gate values): list the input-reading gates in a topological order of the circuit; every gate without input wires is a function of the input-reading gates before it, so the $j$-th input-reading gate is $[\alpha_j(x)+\beta_j(y)+\lambda_j\ge t_j]$ with $\lambda_j$ a function of the values of the earlier input-reading gates;
\item every linear decision tree of depth $k$ on the $2N$ input bits;
\item every deterministic protocol in which one party holds $x$, the other holds $y$, every step is a call to a \emph{greater-than oracle} that returns the bit $[a(x)\ge b(y)]$ for numbers $a(x)$, $b(y)$ that each party computes from its own input and the answers so far, and the output is a function of the answers (at most $k$ calls on every input).
\end{enumerate}

\begin{theorem}\label{thm:ip}
For every integer $N\ge1$, every integer $k\ge0$ and every comparison tree (without one-sided bits) with at most $k$ comparison queries on every path,
\[
\corr(h)\;\le\;\Lambda(N,k):=2^{-N/2}\binom mk+2^{-m}\sum_{i<k}\binom mi\;\le\;\Pr\bigl[\Bin(m,\tfrac12)\le k\bigr],\qquad m=\lfloor N/2\rfloor,
\]
with $\binom mk=0$ for $k>m$. For even $N$ the two bounds are equal: $\corr(h)\le2^{-N/2}\sum_{i\le k}\binom{N/2}{i}$.
\end{theorem}

\paragraph{Scope.} The bound $\Lambda(N,k)$ is below $1$ exactly when $k<\lceil N/2\rceil$ (the binomial form exactly when $k<m$), and as $N$ grows it is $2^{-\Omega(N)}$ only for $k\le\varepsilon N$ with a fixed $\varepsilon<1/4$; at $k=\lceil m/2\rceil$ the bound $\Pr[\Bin(m,\frac12)\le k]$ is at least $1/2$. So this does not give correlation $o(1)$ for $(\frac14+\nu)N$ queries with a fixed $\nu>0$, and it says nothing about circuits with more than $N/2$ input-reading gates, such as polynomial-size depth-two threshold circuits. With one-sided bits allowed for free the statement fails: reading the four input bits computes $\IP_2$ with no comparison query (Section~\ref{sec:general} charges a factor $\sqrt2$ per one-sided bit).

\paragraph{Idea of the proof.} The tree is read as a process that keeps cutting a rectangle $A\times B\subseteq X\times Y$. Split a comparison query on $A\times B$ at a median of the values $a(x)$: at least half of the area gets a constant answer (two ``frozen'' rectangles), and the rest lies in two ``open'' rectangles of at most half the area each, which are split again by the same query. The points that need more than $m$ splits to pass $k$ queries have mass at most $\Pr[\Bin(m,\frac12)<k]$, because each split freezes at least half of what is left: this is the binomial term. By Lindsey's lemma, a rectangle $A\times B$ carries $|\sum_{A\times B}(-1)^{\IP_N}|\le2^{N/2}\sqrt{|A||B|}$; the final rectangles that went through one pattern of splits have total square-root area at most $\sqrt{|X||Y|}$, and there are $\binom mk$ possible patterns of $k$ queries with at most $m$ splits in all.

\begin{corollary}[linear regime]\label{cor:lin}
For every $N\ge2$, every $k$ with $0\le k\le m/2$ and every function $h$ computed by a comparison tree as in Theorem~\ref{thm:ip}, $\corr(h)\le2^{-m(1-H(k/m))}$. In particular, for every $0<\varepsilon\le1/4$ and every $k\le2\varepsilon m$ (that is, $k\le\varepsilon N$ for even $N$),
\[
\corr(h)\le2^{-(1-H(2\varepsilon))m};
\]
for even $N$ this is $2^{-\beta_2(\varepsilon)N}$ with $\beta_2(\varepsilon)=\frac12(1-H(2\varepsilon))$, which is positive for $0<\varepsilon<1/4$. Consequently, for every fixed $0<\varepsilon<1/4$ there are $\beta>0$ and $N_0$ such that $\corr(h)\le2^{-\beta N}$ for every $N\ge N_0$ and every tree with at most $\varepsilon N$ queries on every path.
\end{corollary}

For example, rounded down, $\beta_2(0.05)\ge0.2655$, $\beta_2(0.10)\ge0.1390$, $\beta_2(0.15)\ge0.0593$ and $\beta_2(0.20)\ge0.0145$.

\begin{corollary}[errors and exact computation]\label{cor:err}
Let $N\ge1$, $k<\lceil N/2\rceil$, and let $h$ be computed by a comparison tree with at most $k$ comparison queries on every path. Then $\Pr_{x,y}[h(x,y)\ne\IP_N(x,y)]\ge\frac12(1-\Lambda(N,k))>0$. Explicitly:
\begin{enumerate}[(a),nosep]
\item if $k<m$, the error is at least $\frac12\Pr[\Bin(m,\frac12)>k]\ge2^{-m-1}$;
\item if $N$ is odd and $k=m$, the error is at least $2^{-m-1}(1-2^{-1/2})$.
\end{enumerate}
In particular, computing $\IP_N$ exactly needs $\lceil N/2\rceil$ comparison queries on some path.
\end{corollary}

The last sentence is Gröger and Tur\'an's bound~\cite[Thm.~1 and Sect.~5]{GT91}. Following one constant square of their Lemma~1 down a path gives an error of at least $2^{-2k-1}(1-2^{k-N/2})$ for $k<N/2$; for every $1\le k<m$ part (a) improves this to $\frac12\Pr[\Bin(m,\frac12)>k]\ge2^{-k-2}$ (the probability $\Pr[\Bin(m,\frac12)>k]$ is non-decreasing in $m$ and equals $2^{-k-1}$ at $m=k+1$).

In Corollary~\ref{cor:gt} a protocol may also let one party send a bit in the clear (a function of its own input and the answers so far); $c$ counts these bits. A \emph{public-coin} protocol is a probability distribution over deterministic protocols (both parties see the same random string).

\begin{corollary}[greater-than-oracle protocols]\label{cor:gt}
Let $\Pi$ be a deterministic protocol as in (iv) that makes, on every input, at most $k$ oracle calls and sends at most $c$ bits in the clear, and whose output is a function of the transcript. If $\Pi$ outputs $\IP_N(x,y)$ with probability at least $\frac12+\frac\xi2$ on uniform inputs, with $\xi>0$, then for every integer $t\ge0$
\[
\xi\;\le\;2^{c/2}\binom{t}{k}2^{-N/2}+\Pr\bigl[\Bin(t,\tfrac12)<k\bigr].
\]
\begin{enumerate}[(a),nosep]
\item For $c=0$ and $N\ge2$: $k\ge\frac{N-1}4-\frac12\sqrt{N\ln(1/\xi)}$.
\item For $c\le N$: $\xi\le\Pr\bigl[\Bin\bigl(\lfloor(N-c)/2\rfloor,\tfrac12\bigr)\le k\bigr]$. Hence, if $c\le\gamma N$ and $k\le\varepsilon N$ with $\gamma,\varepsilon\ge0$ and $\delta=\frac{1-\gamma}4-\varepsilon>0$, then $\xi\le\exp\bigl(-4(\delta N-\frac14)^2/N\bigr)$ for every $N>1/(4\delta)$; this is $2^{-\Omega(N)}$ whenever $\gamma+4\varepsilon<1$ is fixed.
\end{enumerate}
The same holds for public-coin protocols that meet the budgets for every random string and output $\IP_N(x,y)$ with probability at least $\frac12+\frac\xi2$ on uniform inputs, averaged over the input and the random string (in particular, protocols whose success probability over the random string is at least $\frac12+\frac\xi2$ for each fixed input).
\end{corollary}

\paragraph{Earlier bounds.} Nisan~\cite[Thms.~1 and~1a]{Nis93} showed that a threshold gate on $n$ variables has a public-coin randomized protocol of cost $O(\log n+\log(1/\delta))$ with error $\delta$; as Chen, Santhanam and Srinivasan explain~\cite[Sect.~1 and the paragraph after Cor.~3.1]{CSS18}, this gives correlation bounds for inner product against threshold circuits of any depth with $s$ gates, for $s$ much smaller than $N/\log N$. Schlesinger's unrefereed draft~\cite[Thm.~3.6]{Sch26} bounds the agreement of comparison trees of depth $k$ with $\IP_N$ by $\frac12+(2N+2)^k2^{-N/2-1}$, again for $k$ up to order $N/\log N$. Our earlier note~\cite{W26} proved correlation $2^{-\Omega(N)}$ for functions of $k\le\varepsilon N$ halfspaces for every fixed $\varepsilon<\varepsilon_0=0.1469\ldots$, and for adaptive comparison trees for every fixed $\varepsilon<\varepsilon_1=0.1315\ldots$, by cutting only the $y$-side into a range tree; it left $\varepsilon_0N\le k<N/2$ open. Lemmas of Chattopadhyay, Lovett and Vinyals~\cite[Lemmas~3.4, 3.6, 3.7]{CLV19} for protocols whose only communication is calls to a greater-than oracle, which together bound the potential $\sum_R(|R|/(|X||Y|))^\eta$ of the rectangles $R$ on which the transcript is constant, combined with Lindsey's lemma, already give correlation $2^{-\Omega(N)}$ with $\IP_N$ for every $k\le\varepsilon N$ with a fixed $\varepsilon<1/4$; they do not state this consequence, and Remark~\ref{rem:clv} derives it. Theorem~\ref{thm:ip} is at least as strong at every even $N$ and every $k$ (Remark~\ref{rem:clv}). Gröger and Tur\'an~\cite[Thm.~3, eq.~(6)]{GT91} bound the average depth of linear decision trees for $\IP_N$ with error; Section~\ref{sec:compare} compares the two bounds and, with the bookkeeping of Section~\ref{sec:general}, gives an average-depth bound with a larger leading constant (Proposition~\ref{prop:avg}). For every matrix with entries in $[-1,1]$, the route through the lemmas of Chattopadhyay, Lovett and Vinyals gives the bound $2^{-A(1-H(k/A))}$ on the left side of Theorem~\ref{thm:gen} for $0<k<A/2$ and nothing for $k\ge A/2$, where $A=\log_2(1/\delta)-c/2$, with $\delta$ the normalized operator norm and $c$ the number of one-sided bits as in Theorem~\ref{thm:gen} (Remark~\ref{rem:clv}); for inner product $A=(N-c)/2$. To our knowledge, three things here are new: the finite binomial forms of Theorems~\ref{thm:gen} and~\ref{thm:ip} and of Corollary~\ref{cor:gt}(b); the error bounds of Corollary~\ref{cor:err} for $N/4\le k<\lceil N/2\rceil$ (there the bound of that route exceeds $1$, and following one constant rectangle of the split gives only the weaker bound discussed after Corollary~\ref{cor:err}); and Proposition~\ref{prop:avg}.

\paragraph{Credit and priority.} The four-rectangle split of a linear test is Lemma~1 of Gr\"oger and Tur\'an~\cite{GT91}, there for two sets of equal size, with the two constant parts of equal side lengths; they follow one constant part to prove the exact-computation bound, and in the proofs of their Theorems~2 and~3 (Lemmas~4, 5, 7 and~8) they recurse into all four rectangles to bound the average depth. In the form used here (two constant rectangles with at least half of the area) it is Lemma~3.6 of~\cite{CLV19}, and the same split at a weighted median drives the algorithm of Impagliazzo, Lovett, Paturi and Schneider~\cite[Lemma~3.1]{ILPS14} for deciding whether some vector of one set dominates some vector of another in every coordinate. Lindsey's lemma is as in Chor and Goldreich~\cite[Lemma~8]{CG88}. What is ours is grouping the final rectangles of the split process by their split pattern, the binomial count of Steps~D--F below, and the resulting finite statements. For inner product without one-sided bits and $k<N/4$, the exponential rates of these statements also follow from the potential route of Remark~\ref{rem:clv}; for other matrices and with one-sided bits, ``Earlier bounds'' says what that route gives. Theorems~\ref{thm:ip} and~\ref{thm:gen} and Corollaries~\ref{cor:lin}--\ref{cor:gt} first appeared in version~1 (hexagon:\linebreak[0]2612.02955v1, 16 December 2026), with a weaker Corollary~\ref{cor:gt}(b) and Proposition~\ref{prop:avg} only for $\theta=\frac12$.

\section{The general theorem}\label{sec:general}

Let $X,Y$ be finite nonempty sets. A \emph{$(k,c)$-tree} is a finite rooted binary tree whose inner nodes carry comparison queries $[a(x)\ge b(y)]$, row bits $u(x)\in\{0,1\}$ or column bits $v(y)\in\{0,1\}$ (all arbitrary functions belonging to the node), with at most $k$ comparison queries and at most $c$ bit queries on every root-to-leaf path, and whose leaves carry labels in $\{0,1\}$; $h(x,y)$ is the label reached by $(x,y)$.

\begin{theorem}\label{thm:gen}
Let $M$ be a real $X\times Y$ matrix with $|M[x,y]|\le1$ for all $x,y$ and operator norm $\sigma$, and put $\delta=\sigma/\sqrt{|X||Y|}$. For every $(k,c)$-tree with labeling $h$ and every integer $t\ge0$,
\[
\frac{\bigl|\sum_{x,y}(-1)^{h(x,y)}M[x,y]\bigr|}{|X||Y|}\;\le\;2^{c/2}\binom tk\,\delta+\Pr\bigl[\Bin(t,\tfrac12)<k\bigr],
\]
with $\binom tk=0$ for $t<k$ and $\Pr[\Bin(t,\frac12)<0]=0$.
\end{theorem}

The parameter $t$ is free; Theorem~\ref{thm:ip} takes $t=\lfloor N/2\rfloor$. The tool is Lindsey's lemma in operator-norm form: for $A\subseteq X$ and $B\subseteq Y$,
\[
\Bigl|\sum_{x\in A,\,y\in B}M[x,y]\Bigr|=\bigl|\mathbf 1_A^{\top}M\mathbf 1_B\bigr|\le\sigma\sqrt{|A||B|}.
\]
So what has to be controlled is the sum of the square roots of the areas of rectangles on which $h$ is constant.

\begin{proof}
\emph{Overview.} Steps A--C cut $X\times Y$ into rectangles on which $h$ is constant and give each a type, its pattern of splits; Step D bounds the square-root area of one type, Step E the mass of the types with many splits, Step F counts the types with few splits, and Step G adds up.

Pad every path with fewer than $k$ comparison queries by trivial queries $[1\ge0]$ above its leaf, so that every path followed by some input has exactly $k$ (the $0$-branch of $[1\ge0]$ is never followed); this changes no value of $h$.

\emph{Step A (split).} Let $A\subseteq X$, $B\subseteq Y$ be nonempty and $a:A\to\R$, $b:B\to\R$. Then there are partitions $A=A_1\sqcup A_0$, $B=B_1\sqcup B_0$ with $a(x)\ge b(y)$ on $A_1\times B_1$, $a(x)<b(y)$ on $A_0\times B_0$, and $|A_1||B_1|+|A_0||B_0|\ge\frac12|A||B|$. (In words: cut both sides at one value $t_0$; on ``high $a$, low $b$'' the answer is $1$, on ``low $a$, high $b$'' it is $0$.) Indeed, let $t_0$ be the $\lceil|A|/2\rceil$-th largest value of $a$ on $A$ (with multiplicity), so $|\{a\ge t_0\}|\ge|A|/2$ and $|\{a>t_0\}|\le\lceil|A|/2\rceil-1<|A|/2$. Put $B_1=\{b\le t_0\}$, $B_0=\{b>t_0\}$. If $|B_1|\ge|B|/2$ take $A_1=\{a\ge t_0\}$, otherwise $A_1=\{a>t_0\}$; let $A_0=A\setminus A_1$. In the first case $a\ge t_0\ge b$ on $A_1\times B_1$ and $a<t_0<b$ on $A_0\times B_0$; in the second $a>t_0\ge b$ on $A_1\times B_1$ and $a\le t_0<b$ on $A_0\times B_0$. With $\lambda=|A_1|/|A|$ and $\mu=|B_1|/|B|$, both $\lambda-\frac12$ and $\mu-\frac12$ are $\ge0$ in the first case and $<0$ in the second, so $\lambda\mu+(1-\lambda)(1-\mu)=\frac12+2(\lambda-\frac12)(\mu-\frac12)\ge\frac12$.

Call $A_1\times B_1$ and $A_0\times B_0$ the \emph{frozen} children of $A\times B$ (the query is constant on each) and $A_1\times B_0$, $A_0\times B_1$ the \emph{open} children; the open children together have at most half the area of $A\times B$.

\emph{Step B (square roots).} By the Cauchy--Schwarz inequality applied to $(\sqrt\lambda,\sqrt{1-\lambda})$ and $(\sqrt\mu,\sqrt{1-\mu})$, 
\[\sqrt{|A_1||B_1|}+\sqrt{|A_0||B_0|}\le\sqrt{|A||B|},\]
and applied to $(\sqrt\lambda,\sqrt{1-\lambda})$ and $(\sqrt{1-\mu},\sqrt\mu)$,
\[\sqrt{|A_1||B_0|}+\sqrt{|A_0||B_1|}\le\sqrt{|A||B|}.\]
 A row bit cuts $A\times B$ into $A'\times B$ and $A''\times B$ with $\sqrt{|A'||B|}+\sqrt{|A''||B|}\le\sqrt2\sqrt{|A||B|}$; a column bit likewise.

\emph{Step C (decomposition).} A \emph{state} is a quadruple $(R,v,\tau,i)$: a nonempty rectangle $R=A\times B$ all of whose points reach the node $v$ of the tree, a finite sequence $\tau$ of positive integers, and a counter $i\ge0$. Start from $(X\times Y,\text{root},(),0)$ and process states as follows, dropping empty rectangles.
\begin{itemize}[nosep]
\item $v$ a leaf: output the \emph{final rectangle} $R$ with \emph{type} $\tau$.
\item $v$ a row bit: continue with $(A'\times B,v',\tau,0)$ and $(A''\times B,v'',\tau,0)$, where $A',A''$ are the two parts of $A$ and $v',v''$ the matching children; column bits likewise.
\item $v$ a comparison query: split $R$ by Step~A with the node's $a,b$. The frozen children go to the matching children $v_1,v_0$ of $v$ with $i+1$ appended to $\tau$ and the counter reset: $(A_1\times B_1,v_1,\tau\cdot(i+1),0)$ and $(A_0\times B_0,v_0,\tau\cdot(i+1),0)$. The open children stay at $v$ with the counter raised: $(A_1\times B_0,v,\tau,i+1)$ and $(A_0\times B_1,v,\tau,i+1)$.
\end{itemize}
So the $j$-th entry of a type is the number of splits its points went through at the $j$-th comparison query on their path, the last of them being the one that froze them; for example, a point frozen at the first split of the first query and at the third split of the second query has type $(1,3)$. The process stops: at one node a chain of open steps at least halves the area each time, so it has length at most $\log_2(|X||Y|)+1$, and the tree is finite. The final rectangles partition $X\times Y$, all points of a final rectangle reach the same leaf, and every type lies in $\Z_{\ge1}^k$. The \emph{size} $s(\tau)$ of a type is the sum of its entries, the total number of splits. Let $\mathcal R_\tau$ be the set of final rectangles of type $\tau$ and $P_\tau=\sum_{R\in\mathcal R_\tau}|R|/(|X||Y|)$, so $\sum_\tau P_\tau=1$.

\emph{Step D (one type).} For every type $\tau$, $\sum_{R\in\mathcal R_\tau}\sqrt{|R|}\le2^{c/2}\sqrt{|X||Y|}$. For a state $S=(R,v,\tau',i)$ let $c(v)$ be the largest number of bit queries on a path from $v$ to a leaf and $W_\tau(S)$ the sum of $\sqrt{|R'|}$ over the final rectangles $R'$ of type $\tau$ produced from $S$. We show $W_\tau(S)\le2^{c(v)/2}\sqrt{|R|}$ by induction over the finite process. At a leaf, $W_\tau(S)\le\sqrt{|R|}$. At a bit query both children have $c\le c(v)-1$, so $W_\tau(S)\le2^{(c(v)-1)/2}(\sqrt{|R'|}+\sqrt{|R''|})\le2^{c(v)/2}\sqrt{|R|}$ by Step~B. At a comparison query there are three cases:
\begin{itemize}[nosep]
\item $\tau'\cdot(i+1)$ is a prefix of $\tau$: final rectangles of type $\tau$ come only from the frozen children;
\item $\tau'$ is a proper prefix of $\tau$ whose next entry exceeds $i+1$ (the points of type $\tau$ are still waiting at this query): they come only from the open children;
\item otherwise none comes from $S$, and $W_\tau(S)=0$.
\end{itemize}
In the first two cases $W_\tau(S)\le2^{c(v)/2}$ times the sum of the two square roots, which is at most $2^{c(v)/2}\sqrt{|R|}$ by Step~B.

\emph{Step E (few points need many splits).} For every $t\ge0$, $\sum_{\tau:\,s(\tau)>t}P_\tau\le\Pr[\Bin(t,\frac12)<k]$. Put $q_j(r)=\Pr[\Bin(r,\frac12)<j]$, the probability that $r$ fair tosses give fewer than $j$ heads; then $q_0\equiv0$, $q_j(0)=1$ for $j\ge1$, $q_{j-1}\le q_j$, and $q_j(r)=\frac12q_{j-1}(r-1)+\frac12q_j(r-1)$ for $j,r\ge1$ (condition on the first toss). Claim: for every state at a node $v$ with exactly $j$ comparison queries on every path from $v$ to a leaf followed by some input ($v$ included) and every $r\ge0$, the fraction of the points of the state's rectangle that go through more than $r$ further splits is at most $q_j(r)$. Induction over the process: for $j=0$ there is no further split; for $j\ge1$, $r=0$ the bound is $1$; a bit query averages two children with the same $j$ and $r$. At a comparison query with $j,r\ge1$, a fraction $f\ge\frac12$ of the rectangle lies in the frozen children, where $j-1$ queries and $r-1$ splits remain, and the rest in the open children, where $j$ queries and $r-1$ splits remain (an empty child is absent and has fraction $0$), so the fraction is at most
\[
fq_{j-1}(r-1)+(1-f)q_j(r-1)\le\tfrac12q_{j-1}(r-1)+\tfrac12q_j(r-1)=q_j(r),
\]
since $q_{j-1}\le q_j$ and $f\ge\frac12$ (moving weight to the frozen side can only lower the average). Apply the claim to the start state with $j=k$, $r=t$: the points whose type has size more than $t$ have mass at most $q_k(t)$.

\emph{Step F (count).} The types $\tau\in\Z_{\ge1}^k$ with $s(\tau)\le t$ number $\binom tk$: such a type is determined by its $k$ partial sums, a set of $k$ distinct elements of $\{1,\dots,t\}$ (for $k=0$ the empty type, counted by $\binom t0=1$).

\emph{Step G (sum).} $h$ is constant on every final rectangle, so, using $|M|\le1$ or Lindsey's lemma type by type,
\[
\Bigl|\sum_{x,y}(-1)^hM\Bigr|\le\sum_\tau\sum_{R\in\mathcal R_\tau}\Bigl|\sum_{(x,y)\in R}M[x,y]\Bigr|\le\sum_\tau\min\Bigl(\sum_{R\in\mathcal R_\tau}|R|,\;\sigma\sum_{R\in\mathcal R_\tau}\sqrt{|R|}\Bigr).
\]
For the types with $s(\tau)\le t$ use the second term with Steps~D and~F: at most $\binom tk\sigma2^{c/2}\sqrt{|X||Y|}$ in all. For the types with $s(\tau)>t$ use the first term with Step~E: at most $\Pr[\Bin(t,\frac12)<k]\,|X||Y|$ in all. Divide by $|X||Y|$.
\end{proof}

\begin{remark}\label{rem:gen}
Maximized over the labeling, the left side is $\mathbb E|\mathbb E[M\mid\ell]|$, where $\ell$ is the leaf reached by a uniform $(x,y)$; so the theorem bounds how much the answers to $k$ adaptive comparison queries reveal about $M$. Nothing is assumed about $|X|$, $|Y|$ or ties. For $k=0$ and $t=0$ the bound is $2^{c/2}\delta$, the discrepancy bound for $c$ bits of communication.
\end{remark}

\section{Proofs of the corollaries}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:ip}]
For $M[x,y]=(-1)^{\IP_N(x,y)}$ we have $MM^{\top}=2^NI$ (two rows $x\ne x'$ have inner product $\sum_y(-1)^{\langle x+x',y\rangle}=0$), so $\sigma=2^{N/2}$ and $\delta=2^{-N/2}$. Theorem~\ref{thm:gen} with $c=0$ and $t=m$ gives $\corr(h)\le\Lambda(N,k)$, and $2^{-N/2}\le2^{-m}$ gives $\Lambda(N,k)\le2^{-m}\sum_{i\le k}\binom mi$, with equality for even $N$.
\end{proof}

The choice $t=m$ is optimal in Theorem~\ref{thm:gen} for $\IP_N$ with $c=0$: for $k\ge1$, raising $t$ from $j$ to $j+1$ changes the bound by $\binom j{k-1}(2^{-N/2}-2^{-j-1})$ (the binomial term drops by $\frac12\Pr[\Bin(j,\frac12)=k-1]$), which is $\le0$ for $j+1\le N/2$ and $\ge0$ for $j+1\ge N/2$; for $k=0$ every $t$ gives $2^{-N/2}$.

\begin{proof}[Proof of Corollary~\ref{cor:lin}]
For $0\le k\le m/2$ put $p=k/m\le\frac12$. Since $p/(1-p)\le1$, each term of $\sum_{i\le k}\binom mip^i(1-p)^{m-i}\le1$ has $p^i(1-p)^{m-i}\ge p^k(1-p)^{m-k}=2^{-mH(p)}$ (for $k=0$ the sum is the single term $i=0$), so $\sum_{i\le k}\binom mi\le2^{mH(k/m)}$, and Theorem~\ref{thm:ip} gives $\corr(h)\le2^{-m(1-H(k/m))}$. If $0<\varepsilon\le\frac14$ and $k\le2\varepsilon m$, then $k/m\le2\varepsilon\le\frac12$ and $H$ is increasing on $[0,\frac12]$, so $\corr(h)\le2^{-(1-H(2\varepsilon))m}$; for even $N$, $m=N/2$; and $H(2\varepsilon)<1$ for $2\varepsilon<\frac12$. For the last sentence let $\varepsilon'=(\varepsilon+\frac14)/2$, so $\varepsilon<\varepsilon'<\frac14$. If $m\ge\varepsilon/(2(\varepsilon'-\varepsilon))$, then every $k\le\varepsilon N\le\varepsilon(2m+1)$ has $k\le2\varepsilon'm$, so
\[
\corr(h)\le2^{-(1-H(2\varepsilon'))m}\le2^{-(1-H(2\varepsilon'))(N-1)/2}\le2^{-\beta N},\qquad \beta=\tfrac13\bigl(1-H(2\varepsilon')\bigr),
\]
using $(N-1)/2\ge N/3$ for $N\ge3$; as $m\ge(N-1)/2$, one may take $N_0=\max\bigl(3,\,1+\varepsilon/(\varepsilon'-\varepsilon)\bigr)$. The same steps give every $\beta<\beta_2(\varepsilon)$: for $\varepsilon<\varepsilon'<\frac14$ and $0<\beta<\frac12(1-H(2\varepsilon'))$ they give $\corr(h)\le2^{-(1-H(2\varepsilon'))(N-1)/2}\le2^{-\beta N}$ for every $N\ge\max\bigl(2,\,1+\varepsilon/(\varepsilon'-\varepsilon),\,(1-H(2\varepsilon'))/(1-H(2\varepsilon')-2\beta)\bigr)$, and $\frac12(1-H(2\varepsilon'))$ increases to $\beta_2(\varepsilon)$ as $\varepsilon'$ decreases to $\varepsilon$, since $H$ is continuous and increasing on $[0,\frac12]$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:err}]
If $h$ differs from $\IP_N$ on a fraction $e$ of the inputs, then $\mathbb E(-1)^{h+\IP_N}=1-2e$, so $1-2e\le\Lambda(N,k)$. (a) For $k<m$, $1-\Lambda(N,k)\ge1-\Pr[\Bin(m,\frac12)\le k]=\Pr[\Bin(m,\frac12)>k]\ge2^{-m}$ (all heads). (b) For odd $N$ and $k=m$, $2^{-N/2}=2^{-m}2^{-1/2}$ gives $\Lambda(N,m)=1-2^{-m}(1-2^{-1/2})$. For $k\ge\lceil N/2\rceil$ the bound $\Lambda(N,k)$ equals $1$: then $k\ge m$; if $k>m$ the first term is $0$ and the second is $1$; if $k=m$ with $N$ even, $\Lambda=\Pr[\Bin(m,\frac12)\le m]=1$. So $\Lambda(N,k)<1$ exactly when $k<\lceil N/2\rceil$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:gt}]
Unfolding $\Pi$ gives a $(k,c)$-tree: an oracle call is a comparison query and a bit sent by the party holding $x$ (holding $y$) is a row (column) bit, each chosen at its node from the answers so far; the output is the leaf label. Since $\mathbb E(-1)^{h+\IP_N}\ge\xi$, the correlation of $h$ is at least $\xi$, and Theorem~\ref{thm:gen} with $\delta=2^{-N/2}$ gives the displayed bound.
\begin{itemize}[nosep]
\item (a), case $k>m/2$: then $k\ge(N-1)/4$, since $m\ge(N-1)/2$.
\item (a), case $k\le m/2$ (here $m\ge1$): by Theorem~\ref{thm:ip} and Hoeffding's inequality, $\xi\le\Pr[\Bin(m,\frac12)\le k]\le\exp(-2(m/2-k)^2/m)$, so $k\ge m/2-\sqrt{m\ln(1/\xi)/2}\ge\frac{N-1}4-\frac12\sqrt{N\ln(1/\xi)}$, using $(N-1)/2\le m\le N/2$.
\item (b): take $t=\lfloor(N-c)/2\rfloor\ge0$. Then $2^{c/2}2^{-N/2}=2^{-(N-c)/2}\le2^{-t}$, and $2^{-t}\binom tk+\Pr[\Bin(t,\frac12)<k]=\Pr[\Bin(t,\frac12)\le k]$. For the second sentence, $t\ge(N-c-1)/2\ge((1-\gamma)N-1)/2$, so $t/2-k\ge\delta N-\frac14>0$ when $N>1/(4\delta)$ (in particular $t\ge1$), and Hoeffding's inequality with $t\le N/2$ gives $\Pr[\Bin(t,\frac12)\le k]\le\exp(-2(t/2-k)^2/t)\le\exp(-4(\delta N-\frac14)^2/N)$.
\end{itemize}
For a public-coin protocol, the success probability averaged over the random string and the uniform input is at least $\frac12+\frac\xi2$, so some fixed random string succeeds with probability at least $\frac12+\frac\xi2$ on uniform inputs; that deterministic protocol meets the same budgets.
\end{proof}

\section{Comparisons, and the open range}\label{sec:compare}

\begin{remark}[the potential route]\label{rem:clv}
For $\frac12<\eta<1$, Chattopadhyay, Lovett and Vinyals~\cite[Lemmas~3.4, 3.6 and~3.7]{CLV19} (their Lemma~3.6 is the split of Step~A in Section~\ref{sec:general}, proved there) show, for protocols whose only communication is calls to a greater-than oracle, that the transcript of $k$ oracle calls is constant on the rectangles $R$ of a partition of $X\times Y$ with $\sum_R(|R|/(|X||Y|))^\eta\le(2^{2\eta-1}-1)^{-k}$; the same applies to comparison trees, which are such protocols (item (iv)). Since $\min(p,\delta\sqrt p)\le\delta^{2-2\eta}p^\eta$ for $0\le p\le1$ (compare $p$ with $\delta^2$), Lindsey's lemma gives, with $z=2^{2\eta-2}$,
\[
\corr(h)\le z^{N/2}(2z-1)^{-k}\qquad\text{for every }\tfrac12<z<1,
\]
and at the best $z$ this is $2^{-(N/2)(1-H(2k/N))}$ for $0<k<N/4$, the bound of Corollary~\ref{cor:lin} for even $N$. For even $N$, Markov's inequality applied to $(2z-1)^{\Bin(N/2,1/2)-k}$ gives $\Pr[\Bin(N/2,\frac12)\le k]\le z^{N/2}(2z-1)^{-k}$ for every such $z$, so Theorem~\ref{thm:ip} is at least as strong at every even $N$ and every $k$. The same argument with the operator-norm form of Lindsey's lemma and a factor $2^{1-\eta}$ per one-sided bit (a bit splits a rectangle in two, and $p_1^\eta+p_2^\eta\le2^{1-\eta}(p_1+p_2)^\eta$) bounds the left side of Theorem~\ref{thm:gen} by $\delta^{2-2\eta}2^{c(1-\eta)}(2^{2\eta-1}-1)^{-k}$ for every $\frac12<\eta<1$. With $z=2^{2\eta-2}$ and $A=\log_2(1/\delta)-c/2$ this is $z^A(2z-1)^{-k}$, so the optimization above with $A$ in place of $N/2$ gives $2^{-A(1-H(k/A))}$ for $0<k<A/2$; for $k\ge A/2$ it gives nothing, since $2z-1\le z^2$ makes $z^A(2z-1)^{-k}\ge z^{A-2k}\ge1$. With $\delta=2^{-N/2}$ this gives the region $\gamma+4\varepsilon<1$ of Corollary~\ref{cor:gt}(b). For $c=0$ and $0\le k\le N/4$ it gives the bound $\exp(-4(N/4-k)^2/N)$, which implies Corollary~\ref{cor:gt}(a) with $N/4$ in place of $(N-1)/4$.
\end{remark}

\paragraph{Average depth.} Gröger and Tur\'an~\cite[Thm.~3, eq.~(6)]{GT91} prove that a linear decision tree computing $\IP_N$ with error at most $e_0<\frac12$ under the uniform distribution has average depth at least $\frac1{2\log_23}(1-2e_0)\bigl(\frac N2+\log_2(1-2e_0)\bigr)$, and by their Section~5 this holds for tests $f(x)+g(y)\ge t$ with arbitrary $f,g$, that is, for comparison trees. With $\xi=1-2e_0$ and worst-case depth $k$ it gives $\xi(\frac N2+\log_2\xi)\le2\log_23\cdot k$: an advantage $O(k/N)$ when $\log_2(1/\xi)=o(N)$, and no restriction on $\xi\le1$ once $k\ge N/(4\log_23)$, that is $k\ge0.1577\ldots N$. Theorem~\ref{thm:ip} gives an exponentially small advantage for every $k\le(\frac14-\nu)N$. Their bound, however, is about average depth.

Gröger and Tur\'an's recursion over all four rectangles, run with the bookkeeping of Section~\ref{sec:general}, gives the following average-depth bound; for $\theta<1-1/\log_23$, fixed $\xi$ and large $N$ its leading term is larger than theirs.

\begin{proposition}\label{prop:avg}
Let $N\ge1$, let $T$ be a comparison tree (no one-sided bits) with $\corr(h)=\xi>0$, let $D$ be the expected number of comparison queries on the path of a uniform input, and let $0<\theta<1$ with $N/2\ge\log_2(1/(\theta\xi))$. Then
\[
D\;\ge\;\frac{(1-\theta)\xi}2\Bigl(\Bigl\lfloor\frac N2-\log_2\frac1{\theta\xi}\Bigr\rfloor+1\Bigr)\;>\;\frac{(1-\theta)\xi}4\Bigl(N-2\log_2\frac1\xi-2\log_2\frac1\theta\Bigr).
\]
In particular, if $N\ge2$ and $N/2\ge\log_2(N/\xi)$, then $D>\frac14(1-\frac1N)\,\xi\,(N-2\log_2\frac1\xi-2\log_2N)$.
\end{proposition}

\begin{proof}
Run Step~C without padding; types are now sequences of positive integers of any length, and Step~D holds for each of them with $c=0$, with the same proof. Let $Z(x,y)$ be the number of splits that $(x,y)$ goes through, which is the size of its type. At a comparison node $v$, every split of a state at $v$ moves at least half of its area to the frozen children, so the states at $v$ with counter $i$ have total area at most $2^{-i}W_v$ (by induction on $i$: each of them is an open child of a state at $v$ with counter $i-1$, and the open children of a state have at most half its area), where $W_v$ is the number of points that reach $v$. Each such state is split once, so the number of splits at $v$, summed over points, is at most
\[
\sum_{i\ge0}2^{-i}W_v=2W_v,\qquad\text{hence}\qquad\mathbb E[Z]\le\sum_v\frac{2W_v}{|X||Y|}=2D .
\]
The types of size at most $t$ number $1+\sum_{s=1}^t2^{s-1}=2^t$ (there are $2^{s-1}$ compositions of $s$). As in Step~G, with Markov's inequality $\Pr[Z\ge t+1]\le2D/(t+1)$, we get $\xi\le2^t2^{-N/2}+2D/(t+1)$ for every integer $t\ge0$. Take $t=\lfloor N/2-\log_2(1/(\theta\xi))\rfloor\ge0$; then $2^t2^{-N/2}\le\theta\xi$, so $(1-\theta)\xi\le2D/(t+1)$, which is the first bound; the second follows from $t+1>N/2-\log_2(1/(\theta\xi))$. The last sentence is the case $\theta=1/N$.
\end{proof}

Gröger and Tur\'an's bound reads $D\ge\frac{\xi}{4\log_23}(N+2\log_2\xi)$. The coefficient of $\xi N$ in Proposition~\ref{prop:avg} is $(1-\theta)/4$, which is larger than $1/(4\log_23)=0.1577\ldots$ exactly when $\theta<1-1/\log_23=0.3690\ldots$. For example, $\theta=\frac14$ gives $D>\frac3{16}\xi(N-2\log_2\frac1\xi-4)$, larger than their bound whenever $N-2\log_2\frac1\xi\ge25.2$, and $\theta=1/N$ gives the leading constant $\frac14$ as $N\to\infty$ for fixed $\xi$. When $N-2\log_2\frac1\xi$ is small their bound can be larger than the second bound of Proposition~\ref{prop:avg}, because of its additive term $2\log_2\frac1\theta$ (for $\theta=\frac14$, whenever $N-2\log_2\frac1\xi\le25.19$); $\theta=\frac12$ was the form of version~1.

\paragraph{The open range.} For a fixed constant advantage, Corollary~\ref{cor:gt} requires $k\ge N/4-O(\sqrt N)$ comparison queries. On the other side, the $k$ queries $[x_i\ge2-y_i]=x_iy_i$, $i\le k$, followed by the parity of the answers, have correlation exactly $2^{-(N-k)}$ with $\IP_N$ (each remaining $x_jy_j$ has $\mathbb E(-1)^{x_jy_j}=\frac12$); so $N-1$ queries reach correlation $\frac12$, and $N$ queries compute $\IP_N$ exactly, while exact computation needs $\lceil N/2\rceil$ (Corollary~\ref{cor:err}). Schlesinger's draft~\cite[p.~16]{Sch26} also notes that $N$ input-reading gates suffice and states as open whether threshold circuits with $(\frac12-\nu)N$ input-reading gates, $\nu>0$ fixed, have advantage $o(1)$ over inner product; Theorem~\ref{thm:ip} gives advantage $2^{-\Omega(N)}$ for $(\frac14-\nu)N$ input-reading gates, and the question stays open between $N/4$ and $N/2$.

\begin{question}
Is there a fixed $\kappa>1/4$ such that every comparison tree with at most $\kappa N$ queries on every path has correlation $o(1)$, or $2^{-\Omega(N)}$, with $\IP_N$? Is there a comparison tree with $(1-\nu)N$ queries, for a fixed $\nu>0$, whose correlation with $\IP_N$ is bounded below by a positive constant?
\end{question}

\section*{Status}

This is version 4 (December 2026) of a record on the preprint server Hexagon (hexagonmath.org), whose identifier is hexagon:2612.02955. Version 1, hexagon:2612.02955v1, was posted on 16 December 2026, and versions 2 and 3 on 21 December 2026. Each version also has a copy on Zenodo. Version 4 changes the title: versions 1--3 were titled `Every function of $(\frac14-\varepsilon)N$ halfspaces has exponentially small correlation with inner product', which claimed as this note's result the linear-regime consequence that lemmas of Chattopadhyay, Lovett and Vinyals imply, and the new title names the note's finite bound. Version 4 also credits them in the abstract for that consequence, derived in Remark~\ref{rem:clv}; says in the introduction, in ``Earlier bounds'' and in ``Credit and priority'' which parts that route also gives; adds to Remark~\ref{rem:clv} the general-matrix form; drops the sentence after Corollary~\ref{cor:lin} that referred to the old title; and adds one sentence to the AI use statement. No theorem, corollary, proposition or proof changes. Version 3 stated Corollary~\ref{cor:gt} for protocols that succeed with probability at least $\frac12+\frac\xi2$ on uniform inputs (version 2: with probability exactly $\frac12+\frac\xi2$), which the proof of its public-coin sentence uses; named in Corollary~\ref{cor:lin} the comparison tree of Theorem~\ref{thm:ip} and added to its proof the fact that every $\beta<\beta_2(\varepsilon)$ can be taken; said in the abstract that the bound on oracle calls is for uniform inputs; and made four clarifications (the convention $0\log0=0$, empty children in Step~E, success for each fixed input in the public-coin sentence, and the description of the potential route in the introduction); no other statement changed in version 3. Version 2 stated Corollary~\ref{cor:gt}(b) for every $N$ and $c\le N$ with $t=\lfloor(N-c)/2\rfloor$ (version 1: even $N$, $\varepsilon\le\frac14$ and $\gamma+H(2\varepsilon)<1$), assumed in its public-coin sentence success only on uniform inputs (version 1: on every input), stated Proposition~\ref{prop:avg} for every $\theta\in(0,1)$ (version 1: $\theta=\frac12$), added it to the abstract and rewrote the comparison with Gr\"oger and Tur\'an's average-depth bound accordingly, limited Remark~\ref{rem:clv} to protocols whose only communication is calls to a greater-than oracle, and added a reason after Corollary~\ref{cor:err}. No machine-checked formal proof accompanies this version. Corrections are posted as new versions of this Hexagon record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Task & AI used\\
\hline
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models working through Claude Code. The question, whether inner product has exponentially small correlation with linearly many halfspaces, was put on the list of next steps by Claude Fable 5.2, and the author chose it. Claude Fable 5.2 found and proved Theorem~\ref{thm:gen} and the corollaries. Separate Claude runs re-derived every proof; separate Claude Opus 5.5 runs recomputed the numbers by program; Claude Opus 5.5 wrote this note; Claude Sonnet 5.5 read drafts, ran computations and searched for citing works. An OpenAI model, Codex (gpt-6.2-sol; gpt-6.2-astra for the last check), checked the proofs and drafts and found the lemmas of Chattopadhyay, Lovett and Vinyals that Remark~\ref{rem:clv} credits; the confirmed items were repaired. A Google Gemini model, reading version~1, proposed the sharper statements of version~2, which Claude Opus 5.5 proved; reading version~2, it proposed the wording changes and proof clarifications of version~3, each checked against the proof. An AI review of version~3, relayed by the author, questioned the novelty of its linear-regime title and prompted the credit in this version. These checks are not peer review.

\end{document}